\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=22mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,longtable}
\usepackage[unicode,hidelinks]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\textup{[R]}}
\newcommand{\V}{\textup{[S]}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\dd}{\mathrm{dist}}
\newtheorem{result}{Theorem}
\newtheorem{cor}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\proofstart}{\par\noindent\textit{Proof.}\ }
\hypersetup{pdfauthor={Sławomir Dubiel},pdftitle={A sharp threshold for queen domination on square boards}}
\title{A sharp threshold for queen domination\\on square boards}
\author{\href{https://orcid.org/0009-0008-7628-398X}{Sławomir Dubiel}\\Independent researcher\\\href{mailto:slawomir.dubiel@gmail.com}{\mdseries\upshape slawomir.dubiel@gmail.com}}
\date{2 January 2027 \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25907199}{doi:10.5281/zenodo.25907199}}
\begin{document}
\maketitle
\begin{abstract}
A queen dominates its own square and the squares on its row, column and two diagonals. We determine the largest $n$ for which $\lfloor n/2\rfloor+1$ queens suffice to dominate the $n\times n$ board. This order is 3952. We exhibit an independent dominating set of 1977 queens and rule out every dominating set of the prescribed size for even $n\ge3954$. Adding a corner extends the lower bound to every $n\ge3953$. For the consecutive orders 3952, 3953 and 3954 the minimum sizes are 1977, 1978 and 1979, respectively, for both forms of domination. We supply the full Lean proof, coordinates and reproduction instructions.
\end{abstract}
\section{Result}
For a positive integer $n$, let $Q_n$ be the queens graph on the squares of $\{0,\ldots,n-1\}^2$. Two distinct squares are adjacent if their first coordinates, second coordinates, coordinate sums or coordinate differences agree. Write $\gamma(Q_n)$ for the domination number and $i(Q_n)$ for the minimum size of an independent dominating set. Mutual attacks are allowed in the definition of $\gamma$. For even $t\ge2$, consider the assertion
\[
  \mathcal B(t)\quad\Longleftrightarrow\quad
  \forall n\in 2\N,\quad n\ge t\ \Longrightarrow\ \gamma(Q_n)\ge n/2+2.
\]
\begin{result}\label{main}
For each even $t\ge2$, $\mathcal B(t)$ holds if and only if $t\ge3954$. Moreover,
\[
 \gamma(Q_{3952})=i(Q_{3952})=1977,\qquad
 \gamma(Q_{3954})=i(Q_{3954})=1979.
\]
\end{result}
\begin{cor}\label{all}
Let $t$ be a positive integer. The inequality
\[
  \gamma(Q_n)\ge\lfloor n/2\rfloor+2
\]
holds for every integer $n\ge t$ if and only if $t\ge3953$. The same holds for $i(Q_n)$. Moreover, $\gamma(Q_{3953})=i(Q_{3953})=1978$.
\end{cor}
Every smaller common threshold includes order 3952, so classifying smaller orders is unnecessary. The corollary leaves open the least threshold for odd orders alone.

\paragraph{Scope of the proof.}
We retain the section and equation numbers of two accompanying texts. We write \R{} for manuscript 0.13 and \V{} for the supplement covering orders from 3994, dated 1 January. Their comments on sharpness as an open problem record the earlier state of the investigation. Section~\ref{lower} gives the argument for the whole range and identifies the precise steps used from these texts. A separate Lean proof covers the whole theorem. Appendix~\ref{route} describes its structure.

Davies~\cite{davies} classifies the even orders admitting $n/2$ queens. The largest such order is 238. Here we allow one more queen. The lower bound builds on orthodox reduction, line weights and the study of nearly arithmetic sequences in work by Kong, Korsky, Babichev and Babicheva~\cite{kong,korsky,bb}. The asymptotic constant in~\cite{bb} satisfies $0.5004575<C<0.500458$. We do not use rounding of that constant to infer a bound at any particular order.

Kong~\cite{limit} states explicitly that $\gamma(Q_n)>\lceil n/2\rceil+1$ for every sufficiently large $n$ (Corollary M06). Finiteness of the exception set was thus known. We determine the last exception to the bound with the floor. The two bounds agree for even $n$. For odd orders the bound with the ceiling requires one additional queen.

For $n=4k+1\ge2349$, Bobrov~\cite{bobrov} announced a computer-assisted exclusion of dominating sets of $2k+1$ queens. This includes the lower bound for 3953. We derive it from the even case and give a construction attaining equality. We do not use Bobrov's computations.

\section{The certificate for order 3952}\label{certificate}
For smaller boards, Davies~\cite[\S9, p.~28]{davies} used four progressions of diagonal labels modulo~4 and the row and column of an extra queen. We give the progressions and an independent placement realizing them at order 3952.

For a set $Q$ let $X,Y,S,D$ be the images of $x,y,x+y,x-y$ on $Q$. These are occupied lines. In the lower bound analysis in \R{}, $X,Y$ denote empty lines. Write $[a,b]_h=\{a,a+h,\ldots,b\}$ when $h>0$ divides $b-a$.
\begin{lemma}\label{runs}
For domination at order 3952 it suffices that $836\in X\cap Y$ and the following inclusions hold.
\begin{equation}\label{lists}
\begin{aligned}
 X\cap Y&\supseteq [1,3951]_2,\\
 S&\supseteq[840,7064]_4\ \cup\ [3114,4782]_4,\\
 D&\supseteq[-3110,3110]_4\ \cup\ [-832,832]_4 .
\end{aligned}
\end{equation}
\end{lemma}
\proofstart A square $(x,y)$ outside the occupied rows and columns has two even coordinates between 0 and 3950. Put
\[
  s=(x+y)/2-1975,\qquad d=(x-y)/2 .
\]
The integers $s,d$ have opposite parity, and $|s|+|d|=\max(|x-1975|,|y-1975|)\le1975$. Suppose both diagonals are empty.
\begin{itemize}
\item For odd $s$, \eqref{lists} gives $s\le-1557$ or $s\ge1559$, together with $|d|\ge418$. Only $(s,d)=(-1557,\pm418)$ remains.
\item For even $s$ we have $s\le-420$ or $s\ge418$, together with $|d|\ge1557$. Only $(s,d)=(418,\pm1557)$ remains.
\end{itemize}
In the first case $\{x,y\}=\{0,836\}$ and in the second $\{x,y\}=\{836,3950\}$. One coordinate is occupied, a contradiction. \hfill$\square$

Table~\ref{witness} in Appendix~\ref{coords} together with the point $(836,836)$ gives the entire placement $Q$. Adding and subtracting the coordinates of \emph{each individual queen} yields the exact lists
\begin{equation}\label{exact}
\begin{aligned}
 X=Y&=[1,3951]_2\cup\{836\},\\
 S&=[840,7064]_4\cup[3114,4782]_4\cup\{962,6334\},\\
 D&=[-3110,3110]_4\cup[-832,832]_4\cup\{\pm2572,\pm2716\}.
\end{aligned}
\end{equation}
Each of the four sets has 1977 elements. Thus all four projections are injective. Lemma~\ref{runs} proves domination, and injectivity proves independence. A direct check of \eqref{exact} takes one pass over the coordinates and four set comparisons. Appendix~\ref{checks} also describes the ray check and the proof in the Lean kernel.

\section{Three consecutive exact values}\label{border}
For any dominating set $P$ on a board of order $n$, put
\begin{equation}\label{borderstep}
 E_n(P)=\{(x+1,y):(x,y)\in P\}\cup\{(0,n),(n+1,n+1)\}.
\end{equation}
The translated square remains dominated. Each new column and each new row contains an added queen. Hence $\gamma(Q_{n+2})\le\gamma(Q_n)+2$ with no restriction on attacks.

For $n=3952$ every coordinate sum in $Q$ is even. The translated sums and differences are odd, whereas those of the two new points are even. The two added queens do not share a diagonal, since the coordinate distances are 3953 and 1. Thus $E_{3952}(Q)$ is independent.

\paragraph{Proof of Theorem~\ref{main}.}
Section~\ref{lower} gives $\mathcal B(3954)$. Section~\ref{certificate} gives $\gamma(Q_{3952})\le1977<3952/2+2$. This rules out every smaller even threshold. Finally,
\[
\begin{aligned}
1979 &\le \gamma(Q_{3954})\le i(Q_{3954})\le |E_{3952}(Q)|=1979,\\
1977 &\le \gamma(Q_{3954})-2\le\gamma(Q_{3952})\le i(Q_{3952})\le |Q|=1977 .
\end{aligned}
\]
Equality holds throughout both chains. \hfill$\square$

The equality at order 3952 also follows independently of Section~\ref{lower}. If at most 1976 queens sufficed, padding the set if necessary would yield domination by $3952/2$ queens, contrary to Theorem~1 of Davies~\cite{davies}.

\paragraph{Proof of Corollary~\ref{all}.}
To any dominating set on the board of order $n$ add one queen at $(n,n)$. It covers the new row and column, giving $\gamma(Q_{n+1})\le\gamma(Q_n)+1$. This step occurs in the proof of Proposition~11(b) in~\cite{corner} and in~\cite[\S9]{davies}. The extension may introduce mutual attacks. For odd $n\ge3953$, Theorem~\ref{main} applied at the even order $n+1$ gives
\[
 i(Q_n)\ge\gamma(Q_n)\ge\gamma(Q_{n+1})-1
 \ge (n+1)/2+1=\lfloor n/2\rfloor+2.
\]
Even $n\ge3953$ satisfy $n\ge3954$, so the theorem applies directly. The independent witness in Section~\ref{certificate} violates both bounds at order 3952. Thus the common threshold is sharp.

For an independent set on the intermediate board take
\[
 P'=\{(x+1,y):(x,y)\in Q\}\cup\{(0,3952)\}.
\]
The translated queens dominate the old square. The new queen covers the added lines and shares no diagonal with a translated queen, since its sum and difference are even while theirs are odd. Thus $P'$ is an independent dominating set of size 1978. The lower bound gives equality. In particular, replacing the bound by $\lceil n/2\rceil+2=1979$ would fail at this order. \hfill$\square$

\section{The lower bound from 3954}\label{lower}
\begin{lemma}\label{tail}
For every even $n\ge3954$ we have $\gamma(Q_n)\ge n/2+2$.
\end{lemma}
\proofstart Write $n=2k=2q-2$. A smaller set can be extended to $q$ queens on distinct squares. If such a set dominated, every intersection of an empty column with an empty row would require a sum or difference hit. A label hits at most two points on the boundary of this grid. Thus $a$ empty columns and $b$ empty rows require at least $a+b-2$ distinct labels. Since $a,b\ge q-2$, repetitions in the four families cost at most six in total.

An axis is mixed if its empty lines occur in both parities. The case of exactly one mixed axis is excluded by \R{}, Section~2, which requires only $q>10$. For $q\ge1998$ we apply \R{}, Sections~2--7 and Appendix~B, with the additional arguments of \V{}, Sections~2--9. We give the division into ranges below and supply the transition for $1978\le q\le1997$. This transition uses Appendix~D of \R{}. The boundary geometry and graph use sets of distinct labels $S,D$. We introduce multiplicities explicitly for the $Z'$ test and the cost calculation $Z^*$, leaving the geometric sets unchanged. We revert to distinct labels for the moment calculation.

\subsection{Neither axis mixed}
By reflections we arrange that every odd line is occupied. For $k\ge2130$ use the ten intervals of the parameter $t\in[1,2]$ in \V{}, Section~2. Check the pointwise inequality at the vertices of the affine regions. On each quadratic piece of $J$ check the endpoints and any interior maximum. Each of the ten intervals covers all $k\ge2130$ because the margin at $2130$ and its coefficient of $k$ are positive, and enlargement by $5/2130$ suffices for larger $k$ as well. Section~\ref{single} gives an alternative using one table.

For $1977\le k\le2129$ we keep the full range of cutoffs in \R{}, Section~2.1, including the sentinel $k$. In the deficit case there are at most twelve positions for the exceptional queen. For each of the two cutoffs $u$ we allow up to two missing differences among $\pm(k-1-u-2j)$, $0\le j<5$. Section~\ref{energy} excludes a zero cutoff throughout this range. For $j\ge5$ a single missing difference would give at least $2j+2$ candidate forced sums across the two signs, of which at most two are released by the exceptional axes. This exceeds the budget of eight extra sums. There are at most $(1+10+45)^2$ choices per position. Unforced entries remain free. In each family we remove one copy of the exceptional label if present on the fixed list.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$k$ & Cutoffs & Positions & Tests & Lists & Rejected mod $8$ & Price\\
\midrule
1977--1996 & 1017 & 11\,752 & 9231 & 32 & 16 & 16\\
1997--2059 & 3189 & 36\,872 & 29\,399 & 60 & 32 & 28\\
2060--2129 & 3555 & 41\,080 & 32\,598 & 0 & 0 & 0\\
\bottomrule\end{tabular}
\end{center}
Tests in the table are counted as in D.1, including cases settled by the maximum price. In the last two rows we get $61\,997$ tests by treating the signs of the missing sum separately. Section~2 of \V{} counts $27\,464$ because it only requires the existence of an admissible sign for a subset of holes. Each of two generators reproduces all 92 records in \file{lower.input} and \file{core.input}, including the signs of the forced and missing entries. Each list requires six free even entries $z_\nu$. We use $z_\nu^2\equiv2z_\nu\pmod8$. For the 16 remaining lists in the first row we check D.2--D.3 with $(A,T)=(540,661),(540,665)$.

We recall how to avoid enumerating sextuples. Let $x,y$ denote the sums of the pair and the quadruple, and $E$ the total sum of squares. Put the pair first, including when it belongs to the differences. For $\lambda\in\{-1,0,1\}^6$ let $i,j$ be the two group sums of the coefficients and $r=\sum\lambda_\nu^2$. Subtracting the two means and applying Cauchy--Schwarz gives
\begin{align*}
 Z&=\sum_\nu\max(A,|z_\nu|)=\max_\lambda\bigl((6-r)A+\lambda\cdot z\bigr),\\
 4Z&\le\max_\lambda\left(4(6-r)A+2ix+jy+
 \sqrt{(4E-2x^2-y^2)(4r-2i^2-j^2)}\right).
\end{align*}
Let $Z_*$ be the floor of the right side divided by four. We test all $729$ directions, checking the sign before squaring. For each price we verify the local inequality of D.2 on $531\,996$ pairs $u\ge v\ge0$, $u+v\le2060$, $u\equiv v\pmod2$. In the notation of D.3 we must have $M(Z)-128\,\dd(W(Z),296\Z)\ge0$. Increasing $Z$ by one increases this quantity by at least $4(A-142)-256>0$. It therefore suffices to substitute $Z_*$. Each of the 16 records gives a negative value for at least one of the two choices of prices. The smallest margin after selecting the better choice is 4216 at $n=3992$. The other 28 lists in the second row are excluded by \V{}, Section~2. The theorem \file{Ortho.no_orthodox_frame} also excludes all 92 lists.

\subsection{Both axes mixed. A common choice for all classes}
Each use of the boundary inequality refers to one subgrid of empty lines. On the original boundary the budget after subtracting required hits is at most 12 incidences. In a cell the budget is $2Z_{ij}$, where $Z_{ij}=S_{i+j}+D_{i-j}+2-X_i-Y_j$ for class sizes of empty lines $X,Y$ and distinct labels $S,D$. The two partitions into opposite strips and middle sections of sides give cases A--D of \V{}, Section~3. We choose a side, an origin $c$ and a modulus $v\in\{4,6\}$ from these costs and heights, before choosing the windows for individual classes.

For $q\ge1998$ we use the spacings of \V{}, Section~3. The 1202 values of $q$ up to 3199 are checked separately. For $q\ge Q=3200$ the smaller support $p$ modulo $d$ satisfies
\[
 p\ge\min\left(\frac q{24},\,\frac{d(q-2)}{q+2d+2}\right).
\]
Normalize by $(q-2)/(Q-2)$ and round capacities upwards to a precision of $10^{-7}$. The decreasing envelope in \V{} then suffices. The endpoint test at 6400, the envelope for steps up to $12\,800$ and monotonicity of the subsequent bound close the unbounded spacing ranges. This step, the continuous weights and the moment bound below give three separate justifications for extending finite checks to infinity.

For $1978\le q\le1997$ the small-support exclusion in D.4 only needs $p\le29$. We have
\[
 q-2-6p-2p^2\ge120,\qquad 2p(p+2)\le1798<q-8 .
\]
Thus each axis occupies at least $\min(d,30)$ classes. For $d\le30$ each has at least four positions, by $U(d)=2+\lfloor(q+2)/d\rfloor$ and $q-2-(d-1)U(d)\ge4$. With exactly 30 occupied classes and $d>30$, one class has more than three positions. The three-row lemma gives a cost of at least 31, as it does for more classes. We use cut 17, both comparisons with earlier starts and both orders of the partners. In the additional test with tightened parameters in Appendix~\ref{checks}, both generators report $199\,737$ comparisons after filtering and agree on the maxima for every $q$. Their earlier trial counts differ because they test in different orders.

We give priority to an admissible origin in the first row and then to one among the first four. Only in the remaining case do we minimize the fifth-row height among admissible sides. After a shift, $v=6$. Without a shift we choose $v=4$ in the nine-row test for exactly three residues modulo three. In the separate five-row test, used when $y_9>\max(H_0,107)$, we choose $v=4$ for a single residue modulo four. Otherwise $v=6$. Ties are settled once. This gives the following order of quantifiers.
\[
   \exists\,(\ell,c,v)\quad
   \forall\, u\in\Z/v\Z,\quad
   N_u\ge\lfloor q/v\rfloor-1\ \Longrightarrow\
   \exists\,(J_u,\mathcal F_u)\quad\mathcal P(\ell,c,v,u,J_u,\mathcal F_u).
\]
Here $\ell$ is the side, $N_u$ is the class size, and $\mathcal P$ requires a run of consecutive actual labels in family $\mathcal F_u$ obtained from window $J_u$. After undoing the window shift, the terms of the run in $S-c$ or $D+c$ have residue $u$ modulo $v$. Agreement of words after a common extension does not by itself count as a hit. We use the return to actual labels in \V{}, Section~4, within the range given by the arm costs. In Section~4 the first hit fixes the word phase. We need $T=28$ or $16$ consecutive labels for $v=4,6$, respectively. With fifteen hits from $p$ to $p+84$, we recover $p+90$ for sums or $p-6$ for differences from the retained part or by forced coverage. Separately, the gap recursion in Section~5 allows every initial phase. A separator between each two successive long gaps is charged to its proper budget. In the case in D.5, sixteen long gaps require fifteen blocks of cost at least two. The budget of 30 leaves nothing at the ends. Interpolation on the same blocks improves the bound for the shifted window in B. On the short interval the bounds in D.5 suffice,
\[
 487<493\le\lfloor q/4\rfloor-1,\qquad
 326<328\le\lfloor q/6\rfloor-1.
\]
For fixed markings in the starting-cell test we negate the existence of a cell meeting both conditions of \R{}, Section~3.6 simultaneously. For each cell with the required run either of the two violations is allowed. Establishing separate existence for each inequality would be insufficient. For the short interval we check $20(3^4+3^6)=16\,200$ markings. The program \file{seed.cpp} finds no admissible pattern of violations.

We make the return to the board explicit. After undoing the window shift let $x'=\alpha x_1+A$, $y'=\beta x_2+B$, where $(x_1,x_2)$ is $(x,y)$ or $(y,x)$ and $\alpha,\beta\in\{-1,1\}$. For $\eta=\pm1$ we have $x'+\eta y'=\delta(x+\sigma y)+A+\eta B$, where $\sigma=\eta\alpha\beta$ and $\delta=\alpha$ without interchange and $\delta=\eta\beta$ after interchange. If the run starts at $w$, in the original family we start at
\[
 a=\begin{cases}
 w-A-\eta B & \delta=1,\\
 A+\eta B-w-v(T-1)&\delta=-1 .
 \end{cases}
\]
The second branch reverses the run. Undoing the symmetry preserves the cost and the absolute difference in empty line counts. Thus in the original coordinates we obtain one cell $(i,j)$, a sign $\sigma$ and an integer $a\equiv i+\sigma j\pmod v$. All $a+vd$, $0\le d<T$, are values of $x+\sigma y$ at queens on the board. In the very same cell
\[
\begin{array}{c|ccc}
 v&T&Z_{ij}&|X_i-Y_j|\\\hline
 4&28&\le3&\le10\\
 6&16&\le2&\le5
\end{array}
\]

\subsection{What may be carried along the graph}
Use a bipartite graph with edges $Z_{ij}<d$, where $(v,d)=(4,7),(6,6)$. All edges belong to one component. In the proof in \V{}, Section~6, translating a selected edge to $(0,0)$ leaves one exceptional cut for $v=6$, specified by $\{0,3\}$ on each side. Its 16 cells use at least $16\cdot6=96$, the entire budget. Yet the four interior cells have total cost $2Z^{(3)}_{00}+4\ge4$. We never traverse isolated vertices. When pricing lines we also retain the fallback requirements of \V{}, Sections~6--8.

After symmetry and removal of $l$ labels outside the starting rectangle, choose a longest interval of consecutive sums in $[0,W+H]$. Its length is at least $T-l$. This interval contains $W$ or $H$ by \R{}, Section~4.2, with the sign and endpoint counts of \V{}, Section~6. Root a spanning tree of the component containing the edges at the resulting axis. For $m=2v$ and an axis ranging from 0 to $W$, carry only the inequality
\[
 b_D(X)=\sum_{d=1}^D(2-\mathbf1_X(d)-\mathbf1_X(W-d))\le l,\qquad
 (m,D,l)=(8,26,6),\ (12,20,5).
\]
We re-establish hits on each edge. Row names below refer to \V{}, Section~6. After entry by \file{start}, the row \file{graph} allows up to eight holes on the new axis. For $m=8$ apply \file{back8} on the old axis and \file{back6} on the new one. For $m=12$ and first cost at most seven use \file{return7} and \file{return5} in the same way.

At cost eight in the latter case we have $4\le z\le5$. The other strip costs $c\le2$. Returning by \file{back8} controls six positions. If all six at the cheaper end are present, there is a triple and $2(c+1)\le6$. Apply \file{clear} up to depth 20. Otherwise a charge on the open arm gives $e\le c-1$. In \file{paid} the incoming inequality up to 20 still holds, and we deduct just one charge. Both cases leave at most two holes up to 20 on the new axis. This proves the inductive step.

In an auxiliary cell $z\le5$ both axes are known. For $m=8$ use \file{first} and \file{help}. For $m=12$ use \file{first} up to 20 and after rotation \file{first2} up to 50. This establishes the first column up to 50 in each orientation. Start with the axis with more holes up to 20 and apply \file{double1} up to 20 if needed. Now \file{control} from the opposite base gives the second column up to 50 for the other axis. Its restriction to 20 allows us to exchange the axes and repeat \file{control}. When there are no holes no additional charge is required.

For example, the difference $-d$ at $(0,d)$ and the sum $W+d$ at $(W,d)$ pay for a hole $d$. These are distinct points. For $1\le d\le50$ and both spans greater than 100 neither is a corner. After exchanging axes an open-arm incidence is off the new base. We never add the costs of both orientations. In a target cell we use only a single charge per hole, justified by \file{seam} and \file{target} in their stated ranges.

The original argument on the short interval requires an additional check. Section~\ref{rebate} shows how to dispense with it. For $m=12$ write $X=x+x'$, $Y=y+y'$ for parent class sizes modulo six. Adding the boundary inequalities for $(x',y)$ and $(x',y')$ gives $2x'+Y-4\le X+Y+z-2$. Exchanging classes and axes gives the following lower bound on each of the four sizes,
\[
 K'=\max\{K,\lceil(K_6-z-2)/2\rceil\},\qquad K_6=q-2-U(2)-2U(6).
\]
In \file{control} at $z=5$ and \file{target} at $z=9$ we use the cell cost before enlargement. In D.6 the $20\cdot155$ comparisons have minimum margins 10 and 2. Using only $K$ would give equality in strict tests at $q=1978$. The moment calculation retains the original $K$.

\subsection{The same progressions, centres and profile}
The comparisons yield 416 pairs of bounds on the sum and maximum of two losses for 343 parameter triples. With the hole counts fixed we take coordinatewise minima over the two orientations. A pair may be dropped only if another pair for those data remains with both bounds at least as large.

After undoing the local symmetries, step two in a cell means step $m$ on the board. In each of the $2m$ label classes choose a longest complete progression, breaking ties by the least initial term. Every local witness bounds the loss of this progression from above. Recompute the centre after making the choice. In particular we do not inherit the centre of a different witness. The individual loss bounds are $\tau=70,58$ for $m=8,12$, respectively, by \R{}, Section~5, and \V{}, Section~7.

In D.7 for $v=6$ we sum rows 0 and 3 and columns 0 and 3 of the same matrix $Z^*$. Removing both intersections with multiplicity two leaves 16 distinct cells of combined cost at least $2h$ and two cells $(0,3),(3,0)$ counted twice. In the notation of D.7 this gives
\[
 4k'-2(a'+b'-48-2\epsilon)\ \ge\ 2h+e_1+e_2 .
\]
We replace actual line costs by admissible lower bounds in the required residue classes and cap each sum of minima at 10. For either order of the intersections we run through all allowed second sums. The table gives minima on the short interval for $G_0=2(K-2\tau-1)-(L-P+\tau)$ and the four margins of \R{}, Section~4.6.
\[
\begin{array}{c|r|rrrr|r}
m&G_0&1&2&3&4&\text{States}\\\hline
8&113&100&178&240&54&6\,376\,700\\
12&3&16&84&12&22&4\,525\,716
\end{array}
\]
Positivity gives all four signs and the centre bound of \V{}, Section~8. For the actual losses $d_\lambda$ put $O=\sum d_\lambda$, $B_0=\sum d_\lambda^2$. We use the same underlying row and column minima for each colour and family. For a fixed profile we may maximize separately to bound $O\le A$ and $B_0\le B$. This relaxes both necessary conditions.

In D.8 five profiles $(q,\delta,w)$ for $m=12$ require strengthening. They are $(1978,0,6)$, $(1984,0,6)$, $(1988,\pm2,10)$ and $(1996,0,6)$. On a cheapest line of cost $t_1$ the three intersection pairs partition the six cells. Each row and each column occurs once. We therefore distribute the cost $t_1$ and the budget of at most $2w$ for minima over three pairs. For each pair use the smaller of its own bound and the bound on the entire intersecting line. By monotonicity leftover units can be given to the last pair. There are at most
\[
 \binom{t_1+2}{2}\binom{2w+2}{2}
\]
allocations per vector pair. We use the same pair of vectors in both directions. When combining colours we retain the key $(m,q,\delta,w)$.

After removing repetitions and labels outside the progressions at least $q-6-O$ queens remain. Apply the parallelogram identity to these queens. The lengths are $\ell_\lambda=N_\lambda-d_\lambda$ where $N_\lambda$ counts distinct labels in a class. In the notation of \V{}, Section~9, Jensen's inequality for the chosen centres and the secant bound for cubes on $[P,L]$ give
\begin{align*}
 \frac{4((q-6-O)^3-q)}{m^2}
 &\le \sum_\lambda\ell_\lambda^3+24L(D_*+B_0)\\
 &\le V-3P^2O+3PB_0+24L(D_*+B_0).
\end{align*}
We check $2(q-6-A)>mP$ at the actual $q$. Thus after moving $3P^2O$ to the left the left side decreases up to $O=A$. Necessarily
\begin{equation}\label{obstruction}
 0\ge\Psi(q)=\frac{4((q-6-A)^3-q)}{m^2}-V+3P^2A-(3P+24L)B-24LD_* .
\end{equation}
For $1978\le q\le1997$ the minima over 650 and 878 profiles are $410004609/8$ and $1026583/6$, respectively. For $q\ge1998$ use $(A,B)=(248,7173),(268,8706)$ from \V{}, Section~9. For $q=q_0+mj$, $1998\le q_0<1998+m$, the margin in the monotonicity test grows by $m$ at each step. The function $f(j)=\Psi(q_0+mj)$ is a cubic polynomial. On all twenty progressions $f(0)$ and the forward differences of orders 1, 2 and 3 at zero are positive. Thus
\[
 f(j)=f(0)+j\Delta f(0)+\binom j2\Delta^2 f(0)+\binom j3\Delta^3 f(0)>0
 \qquad(j\in\Z_{\ge0}).
\]
Both ranges contradict \eqref{obstruction}. This proves Lemma~\ref{tail}. \hfill$\square$

\section{Finding the construction}\label{method}
We describe how we found the witness. This section justifies the construction steps. We use no failed searches to exclude any board.

\subsection{Completing four lists}
Apart from $(836,836)$ the queens have two odd coordinates. We now use $s=(x+y)/2-1975$, $d=(x-y)/2$ for the queens, so
\[
 (x,y)=(1975+s+d,\ 1975+s-d).
\]
On removing the exception $(s,d)=(-1139,0)$ we must match the $s,d$ lists derived from \eqref{exact} so that $s+d$ and $s-d$ each run through $[-1974,1976]_2$ without repetition. We first fixed seven pairs,
\[
\begin{gathered}
 (-1494,126),\ (1192,12),\ (-22,-1358),\ (-12,-1286),\\
 (-8,1286),\ (0,1358),\ (-659,-897).
\end{gathered}
\]
Of the remaining 1969 pairs, the inner group contains 414 even pairs and 238 odd pairs with $661\le |s|\le897$ and $659\le |d|\le895$. The other 1317 pairs are odd and form the outer group. After choosing 10 and 79 individual pairs, respectively, all four remaining lists in each group are symmetric about zero and omit zero. The partition and order are recorded in \file{base/input/pairs.csv}. Identifiers 0, 238 and 239 denote the seven fixed pairs, the outer group and the inner group. The individual pairs come first in each of the latter two groups.

It remains to insert 321 and 619 pairs of the form $\{(s,d),(-s,-d)\}$. For each put $t=\max(|s|,|d|)$ and $u=\min(|s|,|d|)$. The lists for $s,d$ omit zero, so $u>0$. The lists for $s+d,s-d$ omit zero as well, excluding $|s|=|d|$. Hence $t>u$. When taking absolute values retain one entry per sign pair separately in each family. After merging the two families each magnitude has multiplicity one or two. Selecting a row
\[
                (t,u\,;\ p,r),\qquad p=t+u,\quad r=t-u ,
\]
uses one occurrence each of $t,u$ from the label lists and of $p,r$ from the axis lists. In the outer group we restricted the search to $t>778>u$.

\subsection{Two independent orientations}
Build two multigraphs. Add an edge $\{t,u\}$ on label magnitudes and an edge $\{p,r\}$ on axis magnitudes. After all occurrences are used every vertex has degree one or two. Direct an edge from the magnitude on the first list to the one on the second list. A vertex of degree two needs one incoming and one outgoing edge. At degree one the direction is forced.
Every cycle can be oriented consistently, including a two-edge cycle. A path admits such an orientation exactly when its endpoints belong to opposite lists. This condition on both graphs suffices. Bobrov~\cite{orient} uses a related path endpoint test in a construction for orders $4k+1$. The first orientation selects which of $t,u$ will be the positive $s$. The second chooses the sign of $d$, since $|s+d|=p$ for positive $d$ and $|s+d|=r$ for negative $d$. Reversing both signs supplies the opposite entries. This recovers the four signed multisets. They can admit different pairings of coordinates. Two copies of the row $(4,2\,;\,6,2)$ admit both $(4,2),(2,-4)$ and $(2,4),(4,-2)$, together with the negatives in each case. Each of the four projections is the same for the two choices. This is a local example. The signed pairs of the certificate are given in \file{base/input/pairs.csv}.

\subsection{Exact balance near the end of the search}
With $\kappa$ rows to go, write $\mathcal L$ and $\mathcal A$ for the residual multisets of label and axis magnitudes. Since $p+r=2t$, exactly $\kappa$ occurrences in $\mathcal L$ must serve as the larger value $t$ and their sum must equal $(\sum_{b\in\mathcal A} b)/2$. For fixed $c$ initially mark the occurrences $a>c$ as larger. Let
\[
 H=\sum_{a\in\mathcal L}\mathbf1_{a>c},\qquad
 \Delta=c\kappa+\sum_{a\in\mathcal L}\max(0,a-c)-\frac12\sum_{b\in\mathcal A} b .
\]
The occurrences $F$ whose roles are flipped meet both requirements if and only if
\[
 \sum_{a\in F}(2\cdot\mathbf1_{a>c}-1)=H-\kappa,\qquad
 \sum_{a\in F}|a-c|=\Delta .
\]
The first equality counts occurrences. After subtracting $c$ from each selected occurrence, every flip decreases the sum by $|a-c|$, giving the second equality. A dynamic program stores the attainable pairs of sums. For each occurrence we either retain the state or add both contributions. In the search we also imposed heuristic restrictions on distances from $c$. After choosing the roles we still have to find rows with valid orientations.

In the last $\kappa=196$ rows of the inner group, at $c=214$, the certificate gives $H=194$, $\Delta=308$. There are 28 flips and the largest distance is 44. The script \file{design.py} reconstructs this partition and the entire first placement. Two further placements in the package have the same four projections \eqref{exact}. Each has eight images under square symmetries and the three orbits are disjoint. We test both coordinate orders and both independent reflections $z\mapsto3951-z$. Each stabilizer is trivial. These symmetries serve only to compare witnesses. Thus there are at least three inequivalent solutions at order 3952.

\section{Simplifications of the lower bound proof}\label{shortcuts}
Here we give alternative calculations for Section~\ref{lower}. First suppose both axes are unmixed. For two mixed axes we then strengthen the boundary count and simplify the last inequalities. We retain the geometry of \R{} and~\V{}.
\subsection{Two central intervals from energy alone}\label{energy}
Let $n=2k$ and $q=k+1$. After reflection every odd line is occupied. In the notation of \R{}, Section~2.1, $u$ queens have exactly one even coordinate and $v_0$ have two. Each axis has one coordinate beyond the $k$ required lines, so $h=u+2v_0\le2$. After subtracting $k-1$ on both axes put $s=(X+Y)/2$, $d=(X-Y)/2$. In each parity take the smallest sum magnitude with a missing sign. If no such magnitude occurs up to $k-1$, use the sentinel $k$ and retain the original parity. Denote the two cutoffs by $a\ge b$.

For each cutoff $m$ at least $m-1$ sums of smaller magnitude are present. Of the $k-m$ compatible differences of magnitude at most $k-1-m$, at most $h$ can be missing, since on one missing sum only intersections with occupied even lines can be exempt. The sentinel gives an empty difference list. The two sum classes are disjoint, as are the two difference classes. Each family has $k+1-u$ integral labels with multiplicity. Thus $k-5\le a+b\le k+3$.
\[
 E(r)=\frac{r^3-r}{3},\quad T=E(k)+k,\qquad
 G=T-E(a-1)-E(k-a)-E(b-1)-E(k-b).
\]
The sum of squares on a symmetric list of length $r$ and step two is $E(r)$. At a zero cutoff we have $E(-1)=0$, and at a sentinel the sums contribute at least $E(k-1)$. The axis list $(2-k,4-k,\ldots,k)$ has energy $T$. By $2(s^2+d^2)=X^2+Y^2$ the integral labels of both families have energy in $[T-uk^2,T+k^2]$. Each of the $u$ removed queens costs at most $k^2$ in energy. At most four terms are missing from the difference lists in total, so $T-G-4k^2\le T+k^2$.
\begin{equation}\label{identity}
 6G=k^3+3k^2+5k-3-3(k-1)(g^2+z^2),\quad
 g=a-b,\quad z=a+b-k-1 .
\end{equation}
Expansion of the cubes gives the right hand side. We have $-6\le z\le2$. If $12g\ge7k$, then $G\ge-5k^2$, after multiplication of the identity by 48 and omission of the nonpositive term in $z^2$, gives $0\le-k^3+1633k^2+240k-144$. The right hand side is negative for $k\ge1634$. From $12g<7k$ and the bounds on $a+b$ we get $0<b\le a<k$. The full lists before omissions now have exactly $2k-2$ entries. At most $8-2u$ additional labels remain, so $T-uk^2\le T-G+(8-2u)k^2$ and $G\le8k^2$.

If $30g\le17k$, then \eqref{identity}, $z^2\le36$ and $6G\le48k^2$ give $33k^3-39633k^2-92700k+94500\le0$, again impossible for $k\ge1634$. Thus $t=1+g/k$ satisfies $188<120t<190$. In particular $b>2$, $a+11\le k$ and $2b<k-1<2a$. The bound 1634 concerns this restriction alone.

\subsection{One table for \texorpdfstring{$k\ge2130$}{k >= 2130}}\label{single}
Put $k_0=2130$. From~\eqref{identity} we have $457/800<g/k<291/500$. Indeed, if the first inequality failed, substitute $g^2+z^2\le(457k/800)^2+36$ and $6G\le48k^2$. If the second failed, use $g^2+z^2\ge(291k/500)^2$ and $6G\ge-30k^2$. Moving all terms to one side gives a contradiction for $k=k_0$ and all larger $k$ (expand in powers of $k-k_0$, \file{Tight014.lean}). Put
\[
  D=120\cdot7100,\qquad
  I_0=\frac{[1338705,1347864]}D,\qquad I=\frac{[1336705,1349864]}D.
\]
The numbers $\alpha=2a/k$ and $\beta=2-2b/k$ have mean $t\in I_0$. Both lie in $I$, since $D|a+b-k|/k\le2000$. At least one lies in $I_0$, since $D|I_0|=9159>4000$. We use separate maxima only for the integrals. All corrections use the wide interval.

From \file{certificate-2130.json} in \file{base/input/weights.zip} take the vectors $W_j$ keyed by $(120,j,j+1)$. Use $3W_{188}+7W_{189}$ at scale $S=10^8$. The consecutive blocks of 121, 241 and 241 entries give the nonnegative knots of the even piecewise linear functions $F,P,Q$ at spacing $1/120$. For each $Z=P,Q$ check
\[
 F(x)+F(y)+Z(x+y)+Z(x-y)\ge S \qquad (|x|,|y|\le1).
\]
Over the 115,681 integer pairs $(i,j)=120(x+y,x-y)$ with $|i|+|j|\le240$ the respective minima of twice the left hand side are $200000013$ and $200000012$. This suffices by affinity on each cell, as in \R{}, Section~2.1. With $w=120x-j\in[0,1]$ write
\[
 J(x)=2\int_0^1 F+\int_0^x P+\int_0^{2-x}Q,\qquad
 240J(x)=c+2dw+ew^2 .
\]
\begin{center}
\begin{tabular}{@{}rrrr@{}}\toprule
$j$&$c$&$d$&$e$\\\midrule
188&23950786165&$-1134515$&968894\\
189&23949486029&$-165621$&897867\\
190&23950052654&732246&897877\\\bottomrule
\end{tabular}
\end{center}
Each piece is convex. Use the endpoints of its intersection with the relevant interval. Multiplying the maxima over $I$ and $I_0$ by $240\cdot7100^2$ gives $1207331956952933350$ and $1207311500975236832$. For $C_*=(\max_I J+\max_{I_0}J)/2$ we obtain
\[
 480\cdot7100^2(S-C_*)=5036542071829818 .
\]
Apply the quadrature and correction argument of \R{}, Section~2.1, with these weights on $I$ and $2-I$. In both classes we check $w_4\ge\delta$ and $2w_4\ge H+2\delta$. For the interval $T$ of that calculation, $7100\min_T P=243693316320$. The quantities $7100E$ and $7100\max B$ are $8453996000$ and $3138594018616$. Hence
\[
 \frac{k_0(S-C_*)-E-\max B}{S}
   =\frac{632624222109}{568000000000000}>0.
\]
Since $S>C_*$, this contradicts $k(S-C_*)\le E+B$ for every $k\ge k_0$. The scripts \file{checks/one.py} and \file{checks/central.py} use integer and rational arithmetic respectively.

\subsection{A finite sieve for \texorpdfstring{$1977\le k<2130$}{1977 <= k<2130}}\label{lastscreen}
Here is a separate route through the short range. The proof in \file{formal} starts with an actual list of queens. We now use $W_{189}$ alone at scale $10^7$ and multiply every price by $k$. Sums of the parity of $a$ and differences of the parity of $k+a$ have type $P$. The other labels have type $Q$. Let $B_0$ be the cost of the two axes and the four lists before omissions, less $10^7 k^2$. The sum lists omit the ends $\pm a,\pm b$. When using closed trapezoids one must subtract the price of one endpoint of each sum list.

Quadrature as in Section~\ref{single} with the new weights gives $B_0\le-46647000k$ (\file{QuadClose}, lemma \file{sharpBase}). The calculation in \file{WheelInitial} first forces a queen with both coordinates even and a deficit in at least one class in the sense of \R{}, Section~2.1. Write $(X_0,Y_0)$ for its centred coordinates. A deficit implies $|X_0|=|Y_0|$.

Raise the price of a label $i$ to $M=10^7k$ when $240|i|>200k$. This leaves the mandatory lists unchanged. The saving is $M$ minus the price. In class $m$ let $A_m$ be the savings on omitted differences less the savings on distinct forced short sums. Write $R$ for the cost of the two labels of the removed queen. Since there are four places at price $M$ before omissions, the accounting of \file{WheelLedger} and \file{WheelHard} gives
\[
 6647000k+R\le -B_0-4M+R\le A_a+A_b .
\]
Each omission adds at most $7100000k$, each forced short sum subtracts at least $6600000k$. Two omissions in the same class force at least one such sum. Thus $A_m\le7600000k$, and $A_m\le1000000k$ without a deficit. Since $R\ge3419000k$, both classes have a deficit and $R\le8553000k$. An extreme position $|X_0|=k-1$ would cost at least $M$. We are left with $|2a-k+1|=|2b-k+1|=|X_0|$, which gives $a+b=k-1$, $|X_0|=g$ since $a>b$. The cutoffs have different parities, so $k$ is even. Even $a$ would give $R\ge(6316769+9736000)k$, an impossibility (\file{WheelTwin}).

The modules \file{WheelSpots} and \file{WheelPlan} identify the missing differences and the forced sums for each sign. If $X_0=Y_0=g$, two free sums would have to add up to $k+2g>2k$. For $X_0=Y_0=-g$ put $\sigma=0$, and for $X_0=-Y_0$ write $X_0=\sigma g$ for $\sigma=\pm1$. Let $U_0$ combine the two basic sum lists. The full difference list is $U_0\uplus[\pm a,\pm b]$. Each subtraction removes one occurrence. The fixed parts of the sum and difference lists after removing the exceptional queen are as follows.
\[
 \begin{array}{c|cc}
     &s&d\\\hline
 \sigma=0& (U_0\uplus[a,-b])-[-g]&U_0-[0]\\
 |\sigma|=1&U_0-[0]&(U_0\uplus[-\sigma a,\sigma b])-[\sigma g]
 \end{array}
\]
Thus the sizes and totals of the free sum and difference lists are
\[
 (m_1,m_2,x_1,x_2)=
 \begin{cases}(2,4,k-2g,0)&\sigma=0,\\
 (4,2,k,2\sigma g)&|\sigma|=1.
 \end{cases}
 \quad e=G+a^2+b^2+g^2 .
\]
Here $e$ is their combined energy. From this point on use the original prices for all labels, without raising them to $M$. Since $Q(0)=0$, subtracting the prices of $a,b,g$ from $B_0$ gives the net cost $B$. Adding the cost of the six free labels must give a nonnegative result. Module \file{QuadNet} gives an upper bound on $B$. For four triples $(k,a,b)$ we replace quadrature by exact summation.
\[
 (2060,1625,434),\quad (2062,1627,434),\quad
 (2062,1625,436),\quad (2064,1627,436).
\]
Throughout this range $B+56316769k<0$ (\file{ForceCoarse}). One free label of type $P$ would cost at most $6316769k$, with the other five costing at most $5M$ in total. Hence all six have type $Q$, which means even parity in this case. Section~\ref{energy} gives $50k-120<480(b/2)<52k-120$. The following grid suffices.
\[
 k=1978+2i,\quad
 b=2\left(\left\lfloor\frac{50k-120}{480}\right\rfloor+1+j\right),
 \quad 0\le i<76,\quad 0\le j<9.
\]
Indeed, the interval for $b/2$ has length less than nine. Of the $76\cdot9\cdot3=2052$ states, after checking $68k<120g<70k$ and the conditions
\[
 0\le e\le6k^2,\qquad 4\mid e,\qquad
 m_2x_1^2+m_1x_2^2\le m_1m_2 e
\]
only 534 remain. The last inequality follows by Cauchy--Schwarz on each list. Prices rule out all sign partitions in 442 cases. For each list we try all counts of nonnegative entries from zero up to the list size. The quadratic adjustment must be common to both lists. The linear adjustments may depend on the list and the partition since we know separate totals. One valid choice of coefficients per partition suffices. Convexity of the quadratic adjustment extends the knot inequalities over the segments (\file{ForceCeiling}, \file{ForceTariff}). The modules \file{ForceFinite} and \file{ForceCoverage} check the encoded coefficients and grid coverage. The remaining 92 entries form a permutation of the list \file{frames} (\file{ForceCensus}). Restoring the labels of the exceptional queen with the parities now fixed gives \file{matchesLists} by the lemma \file{reconstruction} in \file{FinalShape014}. We can now apply \file{no_orthodox_frame}. Module \file{WheelFinish} gives the conclusion for any list of at most $k+1$ queens with at least one unmixed axis.

\subsection{Two strict inequalities without increasing \texorpdfstring{$K$}{K}}\label{rebate}
Both axes are now mixed. In the proof of Section~\ref{lower} we may replace the adjustment $K'$ of D.6 by a different count of the same incidences. Use $z=Z_{ij}$ before raising the cost. Take distinct labels. In the rectangle $[0,W]\times[0,H]$ denote the local axis sets and label sets by $X,Y,S,D$. At each lattice point count the excess
\[
 b(x,y)=\mathbf1_S(x+y)+\mathbf1_D(x-y)-\mathbf1_X(x)\mathbf1_Y(y)\ge0 .
\]
Let $E$ be the sum of excesses on the two full vertical sides, $B_0,B_H$ the horizontal totals, and $\lambda$ the number of exterior labels. Then
\[
 E+B_0+B_H+2\lambda\le 2z.
\]
A diagonal cutting the perimeter in two points contributes two incidences and a tangent contributes one. The additional excess from counting each corner twice is at most the number of tangents, since one required hit has already been deducted at each corner.

Fix a parity $p$. A subscript $p$ counts elements of that parity, $B_{0,p}$ sums excesses at the corresponding $x$, and $g$ counts differences of that parity in $[-H,-1]$. Let $O$ count sums of that parity in $(W,\max(W,H)]$. The left side excluding its origin needs at least $Y_p-1$ hits. The bottom has $X_p+B_{0,p}$ hits of both kinds combined in that parity. Deduct the nonnegative differences in $[0,W]$ and allow for at most $\lambda$ exterior differences to get
\[
 2g\ge D_p+Y_p-X_p-1-O-B_{0,p}-\lambda .
\]
If $H\le W$, then $O=0$ and we deduct at most $2z-E$. If $W<H$, both horizontal sides together require at least $2|X|+B_{0,p}$ hits. Their difference intervals are disjoint, as are their sum intervals. Only label $H$ can also be counted in $O$. Hence
\[
 O+B_{0,p}+\lambda \le |S|+|D|-2|X|+1=|Y|-|X|+z-1 .
\]
In the second case this gives $2g\ge D_p+X_{1-p}-Y_{1-p}-z$. Use $D_p\ge P$, $K\le X_p,Y_p\le U$ for both parities. After exchanging axes and reflecting as in \file{SupplySequence}, the vertical sides become the bases of the strip under test. Let $e_0,e_1$ be their actual excesses and $M=\max(e_0,e_1)$. In both cases the end of the progression under test satisfies
\[
 2g\ge P+K-U-1-2z+\min(z+1,e_0+e_1)
       \ge G+\min(z+1,M),
 \quad G=\begin{cases}232-2z&m=8,\\148-2z&m=12.\end{cases}
\]
It suffices to check the first period starting at $q=1978$, since adding $m$ to $q$ increases $P+K-U$ by one. This is one inequality per test. We do not add it across ends.

In row \file{control}, with strip cost $c$ and $h$ holes each charged twice, use the excess bound $\min(c-2h,M)$. In row \file{target} use $\min(c,M)$ for the corresponding strip. In both tests compare $48+2F$ with $G+\min(z+1,M)$, where $F$ is the first prefix price from \V{}, Section~6. Keep the remaining row conditions. For opposite strip costs $c,b$ run through all $0\le M\le\max(c,b)$. For $m=12$ the program \file{checks/corner.py} gives the following minima of the right side minus the left side.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Row & Comparisons & $z$ & $M$ & $F$ & Earlier with $K$ & Now\\\midrule
\file{control}&2\,658&5&1&45&0&1\\
\file{target}&277\,910&9&9&45&0&1\\\bottomrule
\end{tabular}
\end{center}
The columns $z,M,F$ describe one minimizer of the new calculation. For instance the second row gives $148-18+9-48-90=1$. The zeros refer to the unadjusted test. The proof using $K'$ has positive margins.

\subsection{Four inequalities and a uniform moment bound}\label{four}
The following argument can replace the enumeration in D.7--8. Retain the prices and estimates of \V{}, Sections~7--9. Write $I\ge J$ for the losses of two intersecting lines. For $m=12$ take the two matrix blocks of \V{}, Section~8. For $(a,i,j)=(0,2,4)$ or $(3,5,1)$ let $z_\nu$ be the cost at $(a,a)$, $A_\nu$ the sum of the two remaining diagonal costs in the block, $B_\nu$ the sum at $(i,j),(j,i)$ and $C_\nu$ the sum over the remaining four cells. Write $e_\nu$ for the sum of the row and column minima at $a$ and $h_\nu$ for the combined sum at $i,j$. Use the same normalized matrix as in \file{MatrixBands}. Set $T_\nu=z_\nu+A_\nu+B_\nu+C_\nu$ and $z=\max z_\nu$.

Let $p(d)$ be the step function with the following left endpoints and values. It is zero below the first threshold.
\[
\begin{array}{c|rrrrrrrrrrrrr}
 d&5&10&15&20&22&26&27&31&33&38&40&48&50\\\hline
 p&2&4&6&7&8&9&10&11&12&13&14&15&16
\end{array}
\]
We use consequences of the 416 price entries (\file{Tariff}, \file{Crossing}). We have $I\le58$, $T_0+T_1=48+6\epsilon$, $\epsilon\le4$ and when $\epsilon=4$ one block costs at most 30. Also $\sum_\nu(e_\nu+h_\nu)\le32-4\epsilon$. Suppressing the block index gives
\[
 2A+h\ge2p(I),\qquad 2B+h\ge2p(J),\qquad
 C\ge\max(h,2e),\quad 2B\ge h .
\]
Thus $T_\nu\ge z_\nu+p(I)+p(J)$. If $p(I)+p(J)\ge28$, then $I\ge40$ and both $z_\nu\ge4$. This forces $\epsilon=3$. Hence $\sum z_\nu\le10$ and $2z_\nu+e_\nu\ge p(I)\ge14$, giving $\sum e_\nu\ge8$ and $\sum h_\nu\le12$. The total would be at least $8+56-12+16=68>66$. Thus $p(I)+p(J)\le27$ and $J\le39$. We claim
\begin{equation}\label{fourineq}
\begin{aligned}
 z+2I+J&\le155, & 2z+5I+4J&\le446,\\
 z+2I&\le138, & 2z+3I+3J&\le286 .
\end{aligned}
\end{equation}
The second bound follows from the first and $I+2J\le136$. For the other three use the following estimates. Constants involving $p$ can be read at the right endpoints of the integer intervals.
\begin{itemize}
\item If $I\le39$, then $z\le72-2p(I)-2p(J)$. Up to 39 we have $d-2p(d)\le13$ and $3d-4p(d)\le65$.
\item For $40\le I\le49$ replace 72 by 68. We have $2I-2p(I)\le68$. Up to 47 we have $3I-4p(I)\le85$. At 48 and 49 the bound is 87, but $p(J)\le12$ gives $3J-4p(J)\le63$.
\item For $I\ge50$ we have $J\le32$, so $J-2p(J)\le10$ and $3J-4p(J)\le52$. Now $z_\nu\ge5$ and $2A+3h\ge40$, so $T_\nu\ge z_\nu+20$. Up to $I=54$ use $z\le\min(27,35-2p(J))$.
\item For $I\ge55$ we have $2A+3h\ge44$ and $T_\nu\ge z_\nu+22$. If $\epsilon\le3$, use $z\le\min(17,29-2p(J))$. When $\epsilon=4$ use $A+h\ge20$, $z_\nu+e\ge10$ and $C\ge h/2+e$. Hence each block costs at least 30. The cheaper one costs exactly 30, so $J\le18$, as $J\ge19$ gives $B\ge6$ and $T_\nu\ge5+20+6$. The other block costs 42, so $z\le20$.
\end{itemize}
Let $x,y$ count axis classes and $s,f$ count label classes. Write $r=U-P$. The parent class count gives $x+y\ge s+f+2-2r-z$. For $m=12$ and $q\ge1978$ the definitions give
\[
 P\ge163,\quad P+1-2r\ge156,\quad K-2r\ge145,\quad
 2(K-2r)-(L-P)\ge279 .
\]
Substitute $1978\le q<1990$ and note that adding 12 increases each of $P,K,L,U$ by one. Using~\eqref{fourineq}, $x,y\ge K$ and $P\le s,f\le L$ gives, with $w=2x+y-s-f-2$,
\[
 x+y-s-1>2I+J,\quad 2w+f>5I+4J+1,\quad
 2w-s+f>4I,\quad 2w>3I+3J+1 .
\]
For $m=8$ the same inequalities follow directly from $I\le70$, $J\le54$ and $K\ge238+\lfloor(q-1978)/8\rfloor$, $L\le257+\lfloor(q-1978)/8\rfloor$. These conditions suffice for either ordering of the losses (\file{Bands1978}).

In~\eqref{obstruction} we can now use $(248,7173)$ and $(268,8706)$ from \V{}, Section~9, already for $q\ge1978$. Module \file{DeepMoment} proves the polynomial comparison alone starting at $q=1941$. It checks $m^2\Psi$ on the first period and the three forward differences on each ray. The number 1941 applies only to that inequality. It does not lower the threshold for the geometry.

\appendix
\section{Finite checks and extent of formalization}\label{checks}
\paragraph{Witness verification.}
The script \file{boards.py} reads the integer coordinates, compares the projections with \eqref{exact}, checks every row by bit masks and verifies the extension \eqref{borderstep}. Independently, \file{visible.cpp} traces eight rays from each queen up to the edge or the first queen. Every empty square on a line containing a queen is seen by a nearest queen on that line. We find zero uncovered squares out of $15\,618\,304$ on the board of order 3952 and $15\,634\,116$ on the board of order 3954. There are zero attacking pairs in each case.

\paragraph{Domain split.}
The program \file{domain.py} requires results for all 153 consecutive values of $k$, including those with no surviving list. It compares the outputs of \file{orth.py} and \file{frames.py} separately against the fixed inputs. In \file{upper_narrow.py} we evaluate prices for the 16 additional cases surviving the test modulo eight. Programs in \file{base/scripts} reproduce the calculation for $q\ge1998$, including the arguments for the unbounded ranges. Programs in \file{base/supplement} extend it and verify both constructions.

\paragraph{Additional checks on the short interval.}
In \file{step.cpp} and \file{upper_other.cpp} we run a second spacing check with the parameters below in the notation of \R{}, Sections~3.1 and 3.4. Columns $L_4,L_6$ refer to the unshifted origin and $y_9\le H_0$.
\[
\begin{array}{c|rrrrrrrr}
 & C&H_0&u&c_0&T_0&R&L_4&L_6\\\hline
 \mathrm A&4&92&16&70&71&59&46&31\\
 \mathrm B&5&113&28&90&90&77&57&38\\
 \mathrm C&5&101&17&78&81&67&54&35\\
 \mathrm D&6&101&18&77&81&67&54&35
\end{array}
\]
For $y_9>H_0$ raise the lengths to at least 56 and 37. After a shift take 15 except in D at $i=5$, where we take 16. The tests \file{phases.py}, \file{more5.py} and \file{gap.py} concern phases and separators. In \file{upper_window.py} the \file{ORIGINAL} rows check D.6 directly. The \file{TRANSFER} rows also use 128 in place of 130 in \file{target} for $m=12$, $z=9$. This number is computed by \file{equal.cpp} on $256\,025$ allocations, taking both ends of the same axis into account. The tests \file{strict.cpp} and \file{upper_profile.py} concern D.7 and D.8, respectively. The original bounds in D.4--8 suffice for the main conclusion. Section~\ref{shortcuts} gives alternatives for the last steps. In particular neither the improvement to 128 nor the additional constraint in \file{common.cpp} is required.

\paragraph{Lean.}
The file \file{SixRuns.lean} proves Lemma~\ref{runs}. The file \file{Board3952.lean} contains the actual coordinates. For each of the four projections $f$ the absence of duplicates follows from equality of the sum of the numbers $2^{f(p)}$ with their bitwise OR. The index $x+3952-y$ makes the difference nonnegative. The kernel checks the coordinate computations. The file \file{Smallest.lean} proves the necessity of $t\ge3954$ for even thresholds, and \file{Border.lean} proves the extension properties. These results do not depend on the reductions of Section~\ref{lower}.

In \file{SharpFinal.lean}, the theorem \file{Q3954.Formal.sharp} completes the proof for even boards. The module \file{SharpAll.lean} derives Corollary~\ref{all}. The theorem \file{sharpAll} combines both thresholds and all three exact values, with no remaining premises about geometry, prices or external computations. The Lean sources suffice for verification. The independent tests below and earlier auxiliary programs also document alternative routes to individual inequalities.

\paragraph{Exhaustive prefix test.}
In \file{checks/direct15.cpp} we enumerate the words directly, dispensing with the reduction in \file{prefixes.cpp}. A word starts with one and stops at the first triple of consecutive ones. If $t>0$ zeros precede this triple, the first zero follows one or two ones and each further zero follows zero to two ones. Split the remaining $h-t$ holes by parity as in \file{CrownTallies}. For $t=0$ the only prefix is the triple itself. This gives exactly
\[
 (h+1)+\sum_{t=1}^h 2\cdot3^{t-1}(h-t+1)=(3^{h+1}-1)/2
\]
words. For $0\le h\le6$ compute both prices for every allowed cost, excess and bound on the number of gaps. For each of the 19 weight pairs the least intercept is the maximum of zero and the deficits at lengths 1 to 50. All gap splits are tested before comparing the two tables. With seven or eight holes in total in a return test the selected end has at most six. For $h=7,8$ we therefore check only word counts.

\clearpage
\section{Reading the Lean proof}\label{route}
\subsection{From domination to a single cell}
The arguments of \file{Q3954.Formal.queens} are an order $n\ge3954$, a proof that $n$ is even, a list of board squares and a proof of domination. For each pair $0\le x,y<n$, the list must contain a square $(u,v)$ such that
\[
 x=u\quad\lor\quad y=v\quad\lor\quad x+y=u+v\quad\lor\quad x-y=u-v.
\]
Differences are taken in~$\Z$. A queen covers its own square. If other queens intervene between an empty square and a queen on the same line, the nearest one suffices. Removing duplicate squares preserves domination. There is no restriction on the relative positions of distinct queens.

In \file{SharpAll}, the theorem \file{queensAll} uses the same relation for every $n\ge3953$. The step \file{corner} adds a queen to any list. The witness \file{middle} is formed by translating and adding the left corner. The lemma \file{middleSeparate} checks its four projections with difference offset 3953. The predicate \file{allFrom} covers all orders and \file{boundFrom} covers even orders only.

\paragraph{The two cases.}
In \file{Optimal.lean} the proof of \file{sufficient} pads a smaller set by calling \file{fill} from \file{Assembly.lean}. The stronger lemma \file{only_mixed} in \file{WheelFinish} also covers the original set. Write $n=2k=2q-2$. In \file{FrameProof} three statements suffice to conclude the proof. \file{Distances} constrains the spacings of the first empty lines. \file{Counting} gives a window with actual hits in the selected class. \file{Phases} resolves the phase in this same window. The proofs are in \file{SharpDistance}, \file{CensusFinal} and \file{NinthFinal}, respectively.

\paragraph{Order of choices.}
The proof of \file{strips} in \file{FrameProof} fixes the orientation, side, origin and modulus before normalizing the classes. The lemma \file{determined} in \file{WindowOne} supplies the first eligible class. Its definition uses the configuration and the previously fixed parameters. We may restrict the argument to that class. There is no need to align the signs of windows in different classes.

More explicitly, let $v\in\{4,6\}$ be the modulus and $X,Y,S,D$ the normalized counts of~\file{MarkState}. Read all subscripts modulo $v$. Choose the least $r$ with $X_r\ge-1$ for which each $\sigma\in\{-1,1\}$ admits $i,j$ such that
\[
 i+\sigma j\equiv r\pmod v,\quad |Y_j-X_i|\le u_v,\quad
 S_{i+j}+D_{i-j}+2-X_i-Y_j\le z_v,
\]
where $(u_4,z_4)=(10,3)$ and $(u_6,z_6)=(5,2)$. The pair may depend on the sign. The class $r$ is common to both signs. With $t=\lfloor q/v\rfloor$ we have $X_r=N_r-t$. For origin $c$ the board cell has indices $(i,j+c)$ and the run has residue $r+\sigma c$. We count labels with multiplicity in~$S,D$. Thus \file{atCell} gives an upper bound on the actual cost at this cell.

In \file{PassMeasure} we count distinct columns hit. Decomposing the gaps bounds the length of an interval that could fail to contain the required window. To trim the boundary, \file{CensusFinal} distinguishes an origin at zero, a late origin in C or D, and all other shifts. We debit the corner costs on disjoint segments. The resulting window retains the origin, class and coordinates of the frame. In \file{NinthFinal} a bound for nine lines combines with the orbit analysis to yield \file{Phases} for the window just constructed.

\paragraph{Two inequalities at the same cell.}
Once the sign is determined, \file{fromOne} chooses a cell satisfying both required inequalities. In \file{MintFinal} we combine the certificates for graph transitions, the centre and the joint balance. The lemma \file{cannot} in \file{MarkPick} rules out the putative mixed configuration. We can therefore use an earlier conditional theorem whose premise is an implication about such a configuration. In~\file{WindowOne} we prove the implication by contradiction. This step explains why a single class suffices.

\clearpage
\subsection{Six rules and eight spacing ranges}
In this appendix we index the heights from zero, following \file{FrameDesign}. After translating the origin write $0=y_0<y_1<\cdots$. Thus $y_i$ in this appendix corresponds to row number $i+1$ under the convention of starting at one. Let $H,u,c,T,R$ denote the values of \file{roof}, \file{lowBand}, \file{highBand}, \file{trigger} and \file{floorBand}, respectively. The budget $C$ is $4,5,5,6$ in cases A--D, respectively.

For three selected rows, let $a,b>0$ be the two successive spacings between them. Their sum is the difference of the extreme heights. The numbers $K,J$ bound the costs at the middle and last rows. The table gives necessary conditions for a violation of the respective rule. We allow enlargements of the candidate set.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Rule & Indices & $(K-C,J-C)$ & Conditions\\\midrule
\file{high} & $0,i,8$ & $(8,16)$ & $a>u,\ b\ge H+2-c,\ a+b>H$\\
\file{low} & $0,i,4$ & $(6,8)$ & $u<a<R,\ T\le a+b\le H$\\
\file{earlyFive} & $0,i,i+4$ & $(6,14)$ & $a\ge R,\ b>s_i$\\
\file{lateFive} & $0,4,8$ & $(8,16)$ & $a\ge c,\ b>s_4$\\
\file{earlyNine} & $0,i,i+8$ & $(2i,2i+16)$ & $a\ge R,\ b\ge45$\\
\file{lateNine} & $0,4,12$ & $(8,24)$ & $a\ge c,\ b\ge3\ell_4$\\\bottomrule
\end{tabular}
\end{center}
For the first rule $1\le i\le4$. In the other rows with a variable $i$ we have $1\le i\le3$. Here $s_i$ denotes \file{spread} and $\ell_4$ denotes \file{shifted} at index $4$. The last two rules additionally require $y_{i-1}\le u$, with $i=4$ in the last one. We test the three possible indices in \file{earlyNine} separately. This gives eight ranges for each of the four cases A--D.

For example, failure of \file{high} requires $y_8\ge H+1$ and $y_i\le c-1$, explaining the term $2$ in the lower bound for $b$. For $i<4$ we have $s_i=25$ when $k\le2059$ and $s_i=21$ from $k=2060$. For $i=4$ the values of $s_4$ are $21,22,23,24$ respectively. In D we always have $\ell_4=16$. In C we use $16$ when $k\ge1997$. In every other case $\ell_4=15$.

\paragraph{A common endpoint.}
For the last two rules there are also $i-1$ distinct spacings $r=y_i-y_t$ with $1\le t<i$. They lie in $[a-u,a)$ and share the second spacing $b$. The lemma \file{together} in \file{BridgePair} chooses a complementary set of residues using the last two rows. Both origins use that same set. When the steps are coprime to $b$, the size of the intersection of two segments of lengths $X,Y\le b$ is bounded by
\[
 \max_{z\bmod b}\#\{0\le j<Y:(z+jf)\bmod b<X\},
 \qquad af\equiv r\pmod b.
\]
For $Y>0$ we can move the least of the $Y$ residues of the second progression to zero. No residue wraps around, so the number of hits cannot decrease. For $Y=0$ the answer is zero. In the remaining cases the simple bound $X+Y$ on the sum of hits is available. Every earlier spacing passing the test for an individual triple remains available when counting partners. On bounded intervals we discard a candidate if it lacks the required number of distinct partners. For $q\ge3200$ the individual triple test suffices.

\clearpage
\subsection{Why finite verification suffices}
Let $p\le r$ be the sizes of the supports of the residues of empty columns and rows modulo $d$, exchanging the axes if necessary, and let $x,y$ be the maximum class sizes. In this subsection $r$ no longer denotes a spacing. For $dL\ge2q-2$ we have $x,y\le L$. Write $h=d-p$ and $D=4(pr+p+r)$. For even $d$, let $w$ be the difference between the numbers of even and odd residues in the smaller support. For odd $d$ put $w=0$.

\paragraph{Two bounds.}
An incidence count and a convolution energy estimate give, among the conditions in \file{LedgerShape},
\begin{align*}
 2qh&\le D+2L(h^2+w^2),\\
 (10^6q-353554dL)\,2(ph-w^2)&\le10^6dD.
\end{align*}
The \file{Wave} modules prove the bound using integer sums after removing the constant and alternating components. The \file{Ledger} modules account for repeated occupied lines. Let $|w|\le i\le\min(p,h)$. If the coefficient in the second inequality at the left endpoint of an interval is nonpositive, $i^2\le ph$ suffices. If it is positive, we first transfer the inequality to the left endpoint with the actual $w$, then replace $w^2$ by $i^2$. The proof is in \file{LoomForce}.

\paragraph{From counts to spacings.}
For $g=\gcd(a,b)$ we necessarily have $2g\le J$. We charge endpoints of runs separately in each class modulo $g$. The numbers $a/g,b/g,(a+b)/g$ are pairwise coprime. A progression with one such step visits every residue modulo another step $m$ in each full period. After removing $t$ residues from a period $m$, with $0\le t\le m$, the number of admissible positions in a segment of length $U$ is at most
\[
 \left\lfloor U/m\right\rfloor(m-t)+\min(U\bmod m,m-t).
\]
For any nonnegative integer weights $\alpha,\beta$, some class has costs $k',j'$ such that $0\le k'\le j'$ and
$g(\alpha k'+\beta j')\le\alpha K+\beta J$.
The class may depend on the weights. The lemma \file{deep} in~\file{SpurDeep} permits us to increase the allowances in that class and choose the deleted residues again. This avoids assuming monotonicity of the final expression in $j'$.

Let $F(d)$ bound the size of every class of empty columns modulo $d$ and let $N$ be a lower bound for their total number. In particular \file{Three.tight} requires
\[
 N\le K+K F(a)+J F(b)+J F(a+b).
\]
Replacing $F$ by a nonincreasing majorant preserves this necessary inequality. If it fails after the replacement, all pairs with both coordinates at least as large are excluded. This is the step \file{possibleOf} in~\file{SpacingWalk}.

\paragraph{Closing both ranges.}
For $1978\le q\le3199$ we use 84 consecutive intervals. From $q=3200$ onwards we use one argument with scale $(q-2)/3198$ and exact integer inequalities. We take $N=A-2$ on $[A,B]$ and $N=q-2$ on the unbounded interval. For $d>305$ the bound from the side length suffices. The module \file{SpacingZone} requires a separate check at the end of each search. The numbers 512 and 2048 only help locate those endpoints. In~\file{SharpDistance} the intervals are joined with a check of adjacency. The result is \file{Piece 1978 0}, where the final zero indicates that there is no upper bound.

\clearpage
\section{Reproducing the result}
Use a fresh copy of \file{Q3954-Lean} (865 modules, core 0.17), Lean~4.37.1 and CPython~3.10 or later. We recommend Linux for standalone use. On macOS the driver requires the separate project monitor, which is not included. Supply the local path in the command below.
\begin{verbatim}
python3 -IB verify.py --workers 8 --lean /path/to/bin/lean
\end{verbatim}
The script then runs \verb|leanchecker -v --fresh SharpAll|. The file \file{build/types.txt} contains definitions, types and lists of axioms. The final theorems use only \file{propext}, \file{Classical.choice} and \file{Quot.sound}. Repeating the command resumes work. A full rerun requires another fresh copy.

The accompanying 0.15 archive documents the additional arguments in Section~\ref{lower} and the tests in Appendix~\ref{checks}. Paths to C++ and Python programs in those parts are relative to that archive. Text \R{} is in \file{base/reference/013} and \V{} in~\file{base/reference/3994}. Descriptions of formalization in earlier materials record the state of the proof at the time.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Question & Main source\\\midrule
Do 1977 queens suffice at order 3952? & Sections 2--3 and Table~\ref{witness}\\
Why does 3953 work for all orders? & Section 3 and \file{SharpAll.lean}\\
Does the argument include two unmixed axes? & \R{} \S2.1, D.1--3 and \V{} \S2\\
Are the side, origin and modulus common? & \R{} \S3, D.4--5 and \V{} \S\S3--5\\
Do the charged hits suffice? & \R{} \S4, D.6 and \V{} \S6\\
Do centres and losses use the same classes? & \R{} D.7--8 and \V{} \S\S7--9\\
Where do the unbounded ranges start? & Section 4 and \V{} \S\S2, 3, 9\\\bottomrule
\end{tabular}
\end{center}
The formalization proves Theorem~\ref{main} and Corollary~\ref{all}. It replaces some arguments in~\R{} and~\V{}. Compare the graph definition with the types of \file{queens} and \file{queensAll}. The extension to all orders was suggested in a private review of version 0.16.

\paragraph{Use of AI tools.}
OpenAI Codex assisted in developing arguments, searching for counterexamples and constructions, programming, formalization and editing both language versions. The verification programs run locally without model calls.

\clearpage
\section{Coordinates of the 1977 queens}\label{coords}
Coordinates start at zero. Take the point $(836,836)$ and the points $(2j+1,y_j)$ for $0\le j<1976$. In the row starting at $j_0$ column $h$ contains $y_{j_0+h}$. For example, the first two points are $(1,2659)$ and $(3,1285)$. The last row has eight values. The same data sorted by the first coordinate appear in \file{base/input/q3952-a.csv}.
\begingroup
\small
\setlength{\tabcolsep}{2.6pt}
\renewcommand{\arraystretch}{1.04}
\begin{longtable}{@{}r@{\quad}*{16}{r}@{}}
\caption{Second coordinates at successive odd values of $x$.}\label{witness}\\
\toprule
$j_0$&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\\midrule
\endfirsthead
\multicolumn{17}{@{}l}{Table~\ref{witness}. Second coordinates, continued.}\\[4pt]
\toprule
$j_0$&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\\midrule
\endhead
\bottomrule
\endfoot
\textbf{0}&2659&1285&1279&1301&2795&1129&1247&1329&1275&845&2619&2693&1303&2861&1019&1157\\
\textbf{16}&2759&2645&1175&2893&2771&1041&1207&1357&2879&2941&1219&2917&3075&2697&927&1261\\
\textbf{32}&2923&1333&1151&2613&2831&2629&1055&1021&2875&1153&1355&1177&1395&2989&2867&1013\\
\textbf{48}&2903&2625&1147&1401&2543&1109&2567&2825&2715&2633&1251&3197&2587&2801&1051&2945\\
\textbf{64}&2539&1225&3047&3145&2727&3049&3111&1385&2863&1409&2959&745&1195&2533&2691&3061\\\addlinespace[2pt]
\textbf{80}&679&3093&2859&1025&1351&2597&2883&3225&739&825&3179&1361&683&1265&2583&1377\\
\textbf{96}&767&653&1299&1413&747&3177&1375&3273&763&1181&2631&2677&3307&2869&3323&1425\\
\textbf{112}&1287&3165&1295&2809&703&2605&1255&1077&851&829&3319&629&2559&1213&791&1221\\
\textbf{128}&2527&3357&3287&2713&815&1389&723&781&707&605&3315&3149&2639&1277&1095&3245\\
\textbf{144}&675&1061&3279&741&3339&3261&731&641&2887&2777&3191&777&2603&2545&3403&2749\\\addlinespace[2pt]
\textbf{160}&719&813&2711&3193&2719&589&743&1373&2779&1313&3399&1289&2707&2669&2679&561\\
\textbf{176}&2843&1233&655&2113&1971&1917&1983&2097&2027&1809&1819&2093&2103&2165&2003&1933\\
\textbf{192}&1987&1777&2051&2157&2171&2061&1807&1937&1831&2193&1891&2053&1991&2145&2187&2177\\
\textbf{208}&1767&2213&1823&1817&1995&1761&1835&1789&1815&2181&2175&1965&2083&1945&1859&1873\\
\textbf{224}&2087&1929&2167&1913&2047&1901&1839&2117&2043&2137&2031&2069&1803&2041&2107&1865\\\addlinespace[2pt]
\textbf{240}&543&1297&3263&2753&2739&737&715&2705&571&3129&1283&2681&2643&769&2615&1365\\
\textbf{256}&1079&709&3215&761&1143&1137&347&793&1235&1293&3195&2529&859&2761&1183&2781\\
\textbf{272}&1263&2721&3175&1241&1131&2817&1359&2905&1159&289&3139&2853&995&729&3051&1193\\
\textbf{288}&1227&329&263&3677&3667&1093&2747&2569&2511&3311&1431&2553&831&1185&1379&355\\
\textbf{304}&495&2977&3683&241&795&3609&1419&2881&503&497&1435&229&479&3681&3651&3617\\\addlinespace[2pt]
\textbf{320}&3751&249&2811&2509&1427&3449&2551&2521&2579&3689&2815&1113&2627&2849&359&3153\\
\textbf{336}&3423&257&3249&1165&1339&521&3679&321&2535&197&231&1433&639&3405&295&2557\\
\textbf{352}&3599&3741&195&353&3775&1085&183&701&1099&2845&251&3461&999&3469&1403&3653\\
\textbf{368}&3739&1369&319&2601&1315&1049&207&2741&3759&3705&539&3645&3611&237&2563&2641\\
\textbf{384}&3647&837&1215&3417&2607&3433&1059&557&3331&3285&3735&1145&511&2609&1123&3853\\\addlinespace[2pt]
\textbf{400}&3055&3825&3747&3761&287&3917&2623&153&3799&2897&3635&3757&59&113&1003&2933\\
\textbf{416}&863&841&115&145&2823&213&3043&2733&2847&565&2999&3073&2683&161&259&1205\\
\textbf{432}&519&1001&887&965&3395&2973&975&49&2911&2885&3851&2953&843&969&1035&2765\\
\textbf{448}&2939&2701&2751&765&3827&1073&3003&945&623&3445&2967&613&2943&1029&3011&3057\\
\textbf{464}&2763&1121&2839&937&963&3009&3083&981&2979&3141&935&3857&3715&3001&2983&3021\\\addlinespace[2pt]
\textbf{480}&1031&3281&943&3117&979&3029&931&3409&3823&3017&1167&3037&31&861&3291&905\\
\textbf{496}&3127&645&2835&1117&3163&953&807&925&2995&2957&3131&3941&143&869&3103&3033\\
\textbf{512}&915&789&2963&3873&83&2993&3375&3053&3783&3845&155&865&3887&637&3167&117\\
\textbf{528}&911&173&3079&81&3939&3893&111&3861&171&3353&1023&2961&159&881&3027&3257\\
\textbf{544}&67&885&879&657&3343&3781&2907&601&1015&3673&3115&3425&779&3041&3899&3737\\\addlinespace[2pt]
\textbf{560}&3943&25&3895&41&3463&21&3335&3637&555&3077&247&3889&891&3769&119&3605\\
\textbf{576}&291&985&3911&5&3435&3397&3675&17&27&3377&3359&585&523&649&3095&177\\
\textbf{592}&3951&549&3415&349&959&3097&883&3921&3695&537&3907&221&279&505&919&529\\
\textbf{608}&827&3865&491&3101&3467&3317&323&317&3199&3793&3903&185&3927&3625&87&3437\\
\textbf{624}&499&3821&219&1&3947&3233&187&3937&3859&357&335&3885&3383&37&131&493\\\addlinespace[2pt]
\textbf{640}&3355&233&595&3217&3875&3697&71&817&3931&3745&3723&293&3147&3613&3871&3849\\
\textbf{656}&3639&301&3443&713&147&133&3623&109&3935&45&3151&309&35&281&3847&137\\
\textbf{672}&599&3897&3643&3725&107&509&243&149&3251&685&135&3881&3711&265&3727&749\\
\textbf{688}&695&625&3855&3665&711&3785&3299&3877&3607&661&3811&3749&3223&609&179&697\\
\textbf{704}&587&217&163&673&3387&3369&603&721&667&3829&531&141&583&3329&647&569\\\addlinespace[2pt]
\textbf{720}&559&2251&2073&1747&2261&2191&2205&1791&1697&1667&1653&2023&1741&2211&1701&2231\\
\textbf{736}&1925&1711&2257&2295&2149&2067&1749&1687&1629&1647&2289&1871&1861&1743&2221&1939\\
\textbf{752}&1989&1875&1941&1895&2101&2223&1993&2099&2045&1635&2081&1887&1709&1619&2229&2007\\
\textbf{768}&1725&1607&2029&2039&2349&1751&1717&2071&2237&1575&1753&2019&2153&1855&2301&2179\\
\textbf{784}&2317&1707&1973&1695&1893&1563&1953&1795&1641&1615&1969&2163&2325&2423&2001&2219\\\addlinespace[2pt]
\textbf{800}&2385&1935&1613&1679&2281&1735&2433&2339&2449&2407&1841&1671&2313&1723&1673&2139\\
\textbf{816}&2269&2459&2341&1715&2065&2287&1821&2151&1541&1683&1781&1755&2121&1475&2377&1659\\
\textbf{832}&2441&2275&1453&1587&1557&2355&1505&2379&1645&1539&1621&1627&1525&1639&2185&1951\\
\textbf{848}&1469&2351&2501&2299&1665&2435&2369&2503&1561&1567&1445&2367&1733&2495&1593&2483\\
\textbf{864}&2421&2499&2125&2447&2353&1459&1437&2507&2245&1463&1589&2319&407&413&1533&2415\\\addlinespace[2pt]
\textbf{880}&395&2395&1845&2307&2345&445&435&3557&423&1471&3531&1691&3491&469&1465&3533\\
\textbf{896}&3479&473&2265&3493&2465&369&2429&3565&3519&449&363&397&2493&3589&451&3525\\
\textbf{912}&427&1559&3511&365&2473&2439&2401&1591&387&1531&3567&2399&475&2247&371&1507\\
\textbf{928}&1569&3509&2273&373&1537&1523&2469&2123&411&1519&3503&409&1461&3573&3583&3561\\
\textbf{944}&467&2371&399&3529&3575&2327&3487&405&1553&433&2437&401&1617&3489&1657&2467\\\addlinespace[2pt]
\textbf{960}&2457&1603&2373&2471&3535&2035&1489&1547&391&1499&2453&3473&2477&2463&2365&1495\\
\textbf{976}&1545&3569&2297&453&403&429&443&3485&455&3513&379&1999&3571&437&3495&465\\
\textbf{992}&3507&3521&3547&3497&1737&381&2405&2455&1585&1487&1473&477&1497&2451&3559&2403\\
\textbf{1008}&2461&1827&415&1479&1577&2347&1493&1483&2293&461&2333&3549&1513&3517&2397&3545\\
\textbf{1024}&463&1623&375&421&3551&1579&3483&389&367&377&2489&3541&447&2431&3539&1975\\\addlinespace[2pt]
\textbf{1040}&1481&2427&2413&3577&1677&441&2381&2443&3579&1703&3475&1551&383&2419&3563&2359\\
\textbf{1056}&1549&1511&1477&3585&439&2391&3523&425&3499&361&1457&3553&3587&3501&431&385\\
\textbf{1072}&1521&3581&1485&457&1685&3477&471&417&2485&3481&459&2259&419&2479&3527&393\\
\textbf{1088}&3515&3505&1605&1643&2105&1555&3555&1535&2417&3537&3543&1631&2361&2487&1705&1443\\
\textbf{1104}&2513&2491&1597&1503&1825&1451&1529&1467&2357&1455&2217&1583&2505&2383&2389&1447\\\addlinespace[2pt]
\textbf{1120}&1581&1515&2285&1651&1449&1599&2481&1915&1765&2311&2425&2323&2329&2411&2305&1571\\
\textbf{1136}&2445&1595&2393&2363&2497&1675&1509&2291&1573&2475&1829&2195&2169&2267&2409&1799\\
\textbf{1152}&2129&1663&1885&2235&1609&1491&1681&1811&2277&2227&1637&2279&2109&1543&1501&1611\\
\textbf{1168}&1517&2215&1669&2271&2337&2015&1565&1731&1949&1527&1625&1787&1981&2335&2309&2155\\
\textbf{1184}&1997&2387&2057&2255&1977&2243&1633&1771&1649&2095&1797&1931&2197&2375&1713&1879\\\addlinespace[2pt]
\textbf{1200}&2233&2199&1601&1911&1921&2343&2225&1943&1721&2331&2241&2063&1869&2315&1905&1851\\
\textbf{1216}&1957&1727&1849&2055&2009&2075&1961&2011&1729&2207&2089&2079&1661&2303&2321&2263\\
\textbf{1232}&2201&1883&1801&1655&1693&2239&2025&1719&2249&1739&2209&1927&3619&2283&2253&2159\\
\textbf{1248}&1745&1759&1689&2203&1877&1699&3391&3381&3303&621&3367&3809&3419&121&3283&3229\\
\textbf{1264}&3347&581&3259&3277&3787&3733&3363&3253&3771&3341&727&201&139&3289&343&485\\\addlinespace[2pt]
\textbf{1280}&651&165&3239&285&95&3325&3255&3201&223&3685&239&69&3815&3265&699&3801\\
\textbf{1296}&3707&3441&3843&225&307&53&3351&3813&103&3669&3915&3641&799&3905&15&3841\\
\textbf{1312}&327&3817&3803&3237&507&3649&311&101&79&337&803&3657&227&205&19&3133\\
\textbf{1328}&3879&253&75&733&691&3717&579&3457&3819&3913&567&65&3615&3593&91&13\\
\textbf{1344}&3763&73&3&3949&3731&97&3451&513&3863&325&23&3765&47&157&751&3633\\\addlinespace[2pt]
\textbf{1360}&3627&541&483&849&3459&85&3123&3421&3031&3373&3671&3729&43&3413&255&29\\
\textbf{1376}&3067&853&2991&3601&535&3401&331&3773&899&3301&3427&3365&591&573&3923&3933\\
\textbf{1392}&275&553&515&3945&39&2965&3659&345&3831&181&3059&61&3703&873&3371&313\\
\textbf{1408}&615&3929&487&3909&55&3925&7&1037&51&909&3171&525&835&277&2935&3349\\
\textbf{1424}&1043&169&607&3293&3071&3065&3883&693&923&3069&3791&989&2927&597&3779&89\\\addlinespace[2pt]
\textbf{1440}&3839&57&11&3869&871&3777&3039&3833&783&3313&63&3085&3795&105&167&897\\
\textbf{1456}&575&957&3867&77&987&3161&3035&917&847&3081&3807&9&819&993&955&3025\\
\textbf{1472}&3143&2997&787&2833&1115&3305&823&3045&659&3089&3919&913&2783&933&127&1101\\
\textbf{1488}&3019&921&2971&833&3007&1161&2919&929&967&949&235&93&3015&809&971&2969\\
\textbf{1504}&867&941&2987&3013&1111&2829&1187&893&939&2921&1007&3337&983&717&3327&3005\\\addlinespace[2pt]
\textbf{1520}&947&2877&123&3185&1199&1249&1011&577&2915&2981&3107&997&99&1065&1039&3901\\
\textbf{1536}&2975&977&1163&2985&3595&2949&3431&2745&3691&3789&563&877&951&3385&1103&1217\\
\textbf{1552}&907&2913&1127&3805&3835&3109&3087&1017&2947&3837&3891&193&315&1053&151&3797\\
\textbf{1568}&1327&33&3663&189&203&125&895&669&2827&1341&3439&2805&215&665&619&3393\\
\textbf{1584}&2891&517&1343&533&2735&3155&303&129&1387&3713&339&305&3411&245&191&1209\\\addlinespace[2pt]
\textbf{1600}&3743&2901&2635&1349&3631&3269&211&297&2547&481&2951&489&3699&1105&2851&3333\\
\textbf{1616}&3767&2865&175&3597&3603&209&351&1393&3655&545&681&2517&3719&3753&1415&3629\\
\textbf{1632}&271&3429&2611&2785&3755&3693&527&1309&3591&797&1323&2837&1135&261&1371&1429\\
\textbf{1648}&1399&501&2523&1441&1139&3701&199&333&299&269&3471&3721&2515&3453&3447&1069\\
\textbf{1664}&2531&341&617&3709&267&973&3455&3241&2571&2789&3119&1397&2519&2873&1439&1381\\\addlinespace[2pt]
\textbf{1680}&1203&2857&283&273&3687&3621&2723&2757&855&3221&2955&1097&811&3661&2791&1045\\
\textbf{1696}&2591&1133&2819&633&775&1229&2687&1169&2767&1189&3091&1421&755&2657&2787&3157\\
\textbf{1712}&3063&2813&2807&3189&735&2709&2871&2585&1335&3181&1307&1269&2667&821&3379&1245\\
\textbf{1728}&3235&3213&1211&1197&687&2653&3407&2085&1843&1909&2147&1881&1919&1813&1907&1833\\
\textbf{1744}&2111&2049&1903&2037&1783&2021&1863&2077&2091&2005&1867&1985&1775&1769&2135&2161\\\addlinespace[2pt]
\textbf{1760}&2115&2189&1955&2133&2127&3465&2183&1773&1763&1805&1959&1897&2059&1757&2119&2013\\
\textbf{1776}&2143&1889&1779&1793&1899&2173&1963&2017&1947&1785&1847&1857&2131&2141&1923&1853\\
\textbf{1792}&1967&2033&1979&1837&3295&2717&1107&3389&1271&1281&1243&2661&551&2637&1171&2577\\
\textbf{1808}&3207&3361&1231&757&1239&3137&3231&1201&547&1405&1347&3173&759&1173&1063&3309\\
\textbf{1824}&3219&689&611&3209&671&2889&3275&705&2855&2673&1311&801&635&3345&3243&3169\\\addlinespace[2pt]
\textbf{1840}&3227&2561&3135&1237&663&593&1423&2729&3159&2737&1391&3321&631&3121&3099&2581\\
\textbf{1856}&2695&1345&3247&1141&2655&785&2663&2525&627&1081&643&1273&1319&2769&3187&677\\
\textbf{1872}&2575&773&3203&2537&2651&3297&3183&2573&1367&2685&3267&2589&771&3125&3211&725\\
\textbf{1888}&1067&1353&2599&2925&1091&857&3271&889&1259&1417&2755&3205&991&2541&1087&2565\\
\textbf{1904}&839&901&1223&805&903&2725&1411&1005&2899&1149&1363&753&2699&1317&1267&1125\\\addlinespace[2pt]
\textbf{1920}&1383&2841&1407&2549&2803&1325&1047&2937&1083&961&2555&2773&2595&2797&1075&2929\\
\textbf{1936}&2895&1321&1119&1337&2799&2617&1027&2689&3023&1253&875&1033&2731&1009&1071&2593\\
\textbf{1952}&2743&2909&1179&1057&2775&1305&1191&2793&2931&1089&2647&1257&1331&3105&2675&2621\\
\textbf{1968}&2703&2821&1155&2649&2671&2665&1291&3113&&&&&&&&\\
\end{longtable}
\endgroup

\begin{thebibliography}{9}
\bibitem{davies} J. Davies, \emph{Dominating $n\times n$ chessboards with $n/2$ queens}, Theorem 1 and \S9, 2026. \href{https://hexagonmath.org/pdf/2612.00256v2}{Hexagon 2612.00256v2}.
\bibitem{kong} Y. Kong, \emph{Orthodox queen domination: finite constructions and an asymptotic density gap}, Theorem 2.3, 2026. \href{https://arxiv.org/abs/2609.01513v2}{arXiv 2609.01513v2}.
\bibitem{korsky} S. Korsky, \emph{A $(1/2+c)n$ Lower Bound for Queen Domination}, Theorem 1.1, 2026. \href{https://hexagonmath.org/pdf/2612.00069v1}{Hexagon 2612.00069v1}.
\bibitem{bb} D. Babichev and T. Babicheva, \emph{The Asymptotic Domination Number of the Square Queens Graph}, Corollary 1.2 and Theorems 1.3--1.4, \href{https://arxiv.org/abs/2612.30243v1}{arXiv 2612.30243v1}.

\bibitem{limit} Y. Kong, \emph{The asymptotic constant for queen domination on square boards}, Corollary 1.3 (M06), 2026. \href{https://github.com/YixiangKong/queen-domination-limit/blob/v1.0.0/paper/results.tex}{Version 1.0.0}, \href{https://doi.org/10.5281/zenodo.25294915}{doi:10.5281/zenodo.25294915}.
\bibitem{corner} S. Bozóki, P. Gál, I. Marosi and W. D. Weakley, \emph{Domination of the rectangular queen's graph}, proof of Proposition 11(b), \href{https://arxiv.org/pdf/1606.02060v2\#page=19}{arXiv 1606.02060v2}.
\bibitem{bobrov} A. Bobrov, \emph{Threshold 2349}, computer-assisted result for $4k+1$, \href{https://github.com/AndreyBobrov/queens-cover/blob/8c7680f816cc44a632f989d1c1e1d1fb9e7fcb5f/dokazatelstva/porog2349.md}{version 8c7680f}, 2027.
\bibitem{orient} A. Bobrov, \emph{queens-cover}, commit 9cd056f, 2026. \href{https://github.com/AndreyBobrov/queens-cover/blob/9cd056f9e26dc1565e257b89c1a81b0ae3d5603d/src/sborka.cpp\#L1-L28}{\file{sborka.cpp}} (\file{orient}), \href{https://github.com/AndreyBobrov/queens-cover/blob/9cd056f9e26dc1565e257b89c1a81b0ae3d5603d/src/povorot.py\#L27-L38}{\file{povorot.py}} (\file{fits}).
\end{thebibliography}
\end{document}